\documentclass[11pt,a4paper]{article}

\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsfonts,mathtools}
\usepackage{bm}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{authblk}
\usepackage{microtype}
\usepackage{enumitem}

\hypersetup{
    colorlinks=true,
    linkcolor=blue,
    citecolor=blue,
    urlcolor=blue
}

\numberwithin{equation}{section}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\LambdaP}{\Lambda}

\newcommand{\vect}[1]{\boldsymbol{#1}}

\title{\textbf{Point-Density Thermodynamics:}\\
A Measure-Theoretic Formulation of Thermodynamic Density}

\author[1]{Rajesh Dachiraju}
\affil[1]{Independent Researcher, Hyderabad, India\\

rajesh.dachiraju@gmail.com}

\date{today}

\begin{document}
\maketitle

\begin{abstract}

The notion of density used in thermodynamics is ordinarily identified
with particle number per unit volume or with molar density. This paper
examines a more general construction in which the primitive density
object is a positive measure on a measurable space. The construction
is based on the Point Density Measure introduced in a separate
measure-theoretic formulation. If the Point Density Measure
\(\Lambda\) is absolutely continuous with respect to the physical
volume measure \(V\), its density representation is defined by the
Radon--Nikodym derivative
\[
n=\frac{\dd\Lambda}{\dd V}.
\]
The quantity \(n\) is not assumed a priori to equal \(N/V\).

A thermodynamic formulation is constructed by taking as a constitutive
postulate the relation
\[
PV=n n_*RT\frac{\partial V}{\partial n},
\]
where \(n_*\) is a normalization scale. This relation is equivalently
written
\[
P=nRTZ_{\Lambda}(n,T),
\]
where \(Z_{\Lambda}\) is a dimensionless Point-Density response
function. A Helmholtz free-energy density is then constructed from
\(Z_{\Lambda}\), and the associated entropy, internal energy, chemical
potential, and stability conditions are derived.

The mathematical formulation shows that the proposed description
contains ordinary ideal-gas thermodynamics as a calibrated limiting
case. Consequently, the introduction of a Point Density Measure by
itself does not establish a modification of established thermodynamics.
A physically distinct theory requires an independently specified
Point Density Measure and a measurable mapping between that measure
and conventional thermodynamic observables.

A spatially nonuniform thermodynamic extension is also formulated
through a gradient free-energy functional. The resulting construction
is presented strictly as an extension of equilibrium and continuum
thermodynamics. No wave-mechanical or Hamilton--Jacobi assumptions are
introduced.

The purpose of the paper is therefore foundational: to establish a
precise mathematical language in which Point Density can serve as a
thermodynamic state variable, to identify the assumptions required for
such a formulation, and to separate mathematical consequences from
claims requiring empirical verification.
\end{abstract}

\section{Introduction}

Thermodynamic theories require a specification of the extensive and
intensive variables used to characterize macroscopic states. In the
usual description of a homogeneous material, particle number \(N\),
volume \(V\), and temperature \(T\) are employed, with a number density
or molar density introduced through ratios such as
\[
N/V.
\]

Such a ratio is, however, a particular representation of a more
general mathematical concept: the distribution of points or objects
over a measurable domain.

The purpose of the present paper is to investigate the consequences of
taking this distinction seriously in thermodynamics.

Let
\[
(\Omega,\mathcal B)
\]
be a measurable space and let
\[
\Lambda:\mathcal B\rightarrow[0,\infty]
\]
be a positive measure describing a distribution of points. The
Point Density Measure framework treats \(\Lambda\) as the intrinsic
object, while an ordinary density function appears only after a
reference measure has been selected.

In particular, if
\[
\Lambda\ll\mu,
\]
then
\[
n=\frac{\dd\Lambda}{\dd\mu}
\]
exists as a Radon--Nikodym derivative.

The distinction is important because the density representation
depends on the reference measure, whereas the measure itself does not.

The Point Density Measure framework was introduced independently as a
measure-theoretic formulation of point density and its applications to
geometric probability \cite{hexagon:2610.00203v1}. The present paper develops
one possible thermodynamic application of that mathematical structure.

The central question is:

\begin{quote}
Can a thermodynamic theory be formulated with a Point Density Measure
as its primitive density object without identifying that density
a priori with \(N/V\)?
\end{quote}

The answer developed here is affirmative at the level of mathematical
formulation. However, the distinction between this formulation and
conventional thermodynamics must be stated carefully.

In particular, a change of variables is not by itself a new physical
theory. A genuinely distinct physical formulation requires an
independent operational definition of the Point Density Measure and
experimentally distinguishable consequences.

The paper therefore has three objectives:

\begin{enumerate}[label=(\roman*)]
\item formulate Point Density rigorously as a measure-theoretic
state variable;
\item construct a thermodynamically consistent equation of state from
the proposed Point-Density law; and
\item identify precisely which aspects are mathematical
reformulations and which would constitute empirical extensions of
conventional thermodynamics.
\end{enumerate}

\section{Literature Survey}

The present formulation draws on several established bodies of work: measure theory, equilibrium thermodynamics and statistical mechanics, and gradient theories of nonuniform systems. These literatures provide mathematical and physical context for the proposed Point-Density construction, while also clarifying which parts of the present paper are definitions, which are constitutive assumptions, and which would require empirical support.

\paragraph{Measure-theoretic densities.}
The Radon--Nikodym theorem gives a standard representation of a measure that is absolutely continuous with respect to a reference measure. Its derivative is defined only up to equality almost everywhere and depends on the chosen reference measure \cite{bogachev:2007}. Accordingly, writing a point measure relative to physical volume is a familiar measure-theoretic construction. It supplies a precise representation for a density field, but does not by itself assign that field a new physical interpretation. The physical content must come from an operational specification of the measure and its relation to observables.

\paragraph{Thermodynamic potentials and equations of state.}
Classical thermodynamics and its statistical-mechanical foundations organize equilibrium states through thermodynamic potentials and their natural variables \cite{gibbs:1902,callen:1985}. Pressure, entropy, and chemical potential are related through derivatives of a common potential; this imposes integrability relations, while a mechanical equation of state alone generally does not determine all caloric properties. In this setting, replacing the conventional density coordinate by another variable is mathematically possible, but its units, calibration, and connection to extensive quantities must be specified. The relation \(P=nRTZ_{\Lambda}\) is therefore a constitutive proposal in this paper, rather than a consequence of the Radon--Nikodym theorem or of the standard thermodynamic identities.

\paragraph{Density expansions in statistical mechanics.}
For ordinary gases, the virial expansion expresses deviations from ideal-gas behavior as a series in number density; statistical-mechanical cluster expansions relate its coefficients to particle interactions \cite{mayer:1937}. The proposed expansion of \(Z_{\Lambda}\) in powers of Point Density has the same formal structure. That resemblance does not identify \(B_{\Lambda}\) with a conventional virial coefficient: such an identification would require a specified calibration between Point Density and number or molar density, along with a microscopic or empirical determination of the coefficients. The measure-theoretic definition alone predicts neither their values nor their temperature dependence.

\paragraph{Gradient free energies.}
Thermodynamic descriptions of nonuniform density also have a substantial history. Van der Waals developed a capillarity theory based on continuous spatial variation of density, and Cahn and Hilliard later formulated a square-gradient free energy for nonuniform systems \cite{vanderwaals:1894,cahnhilliard:1958}. The functional used here belongs to this established family of continuum models. Its application to Point Density is a change in the chosen field variable; the gradient term alone does not establish a distinct physical degree of freedom.

Taken together, these sources support the mathematical tools and thermodynamic structures used below, but they do not establish that the Point Density Measure differs physically from conventional counting or molar measures. The contribution claimed here is a proposed measure-based organization of a thermodynamic state variable and its constitutive relations. A stronger physical claim requires an independent operational definition of \(\Lambda\), a measurable calibration to conventional observables, and predictions that can be tested independently.

\section{Measure-Theoretic Foundation}

\subsection{Point Density Measure}

Let
\[
(\Omega,\mathcal B)
\]
be a measurable space.

A Point Density Measure is a positive measure
\[
\LambdaP:\mathcal B\rightarrow[0,\infty]
\]
such that
\[
\LambdaP(A)\geq0
\]
for every measurable set \(A\in\mathcal B\), together with the usual
countable additivity condition
\[
\LambdaP\left(\bigcup_{i=1}^{\infty}A_i\right)
=
\sum_{i=1}^{\infty}\LambdaP(A_i)
\]
for pairwise disjoint measurable sets.

The measure is assumed to be locally finite on the physical domain
under consideration.

The central conceptual distinction is

\begin{equation}
\boxed{
\LambdaP
\neq
\frac{\dd\LambdaP}{\dd\mu}.
}
\end{equation}

The first object is the measure. The second is its density
representation relative to a reference measure.

This distinction is analogous to the distinction between a measure and
a coordinate representation of that measure.

\subsection{Physical Volume Measure}

Thermodynamics introduces a physical volume. Let
\[
V
\]
denote the physical volume measure on \(\Omega\).

For thermodynamic applications we require
\[
\LambdaP\ll V.
\]

The Radon--Nikodym theorem then gives a measurable nonnegative function
\(n(x)\) satisfying
\begin{equation}
\boxed{
n(x)=\frac{\dd\LambdaP}{\dd V}(x).
}
\label{eq:RN}
\end{equation}

Consequently,
\begin{equation}
\boxed{
\LambdaP(A)=\int_A n(x)\,\dd V(x)
}
\label{eq:measure}
\end{equation}
for every measurable region \(A\).

The function \(n\) will be called the \emph{Point Density}.

Importantly, equation~\eqref{eq:RN} does not imply
\[
n=\frac NV.
\]

The latter follows only if the Point Density Measure itself is
identified with the conventional counting measure whose total measure
is \(N\).

That identification is not made in the present construction.

\subsection{Homogeneous Point Density}

For a homogeneous thermodynamic state,
\[
n(x)=n
\]
is constant throughout the system.

Equation~\eqref{eq:measure} then becomes
\[
\LambdaP(\Omega)=nV.
\]

Thus
\begin{equation}
\boxed{
n=\frac{\LambdaP(\Omega)}{V}.
}
\label{eq:homogeneous}
\end{equation}

This expression resembles ordinary number density but contains
\(\LambdaP(\Omega)\), rather than necessarily \(N\).

The distinction is therefore explicit:
\[
\boxed{
\frac{\LambdaP(\Omega)}{V}
\quad\text{need not equal}\quad
\frac NV.
}
\]

\section{Thermodynamic State Space}

Consider a homogeneous equilibrium state described by
\[
(n,T,V).
\]

The Point Density \(n\) is treated as a thermodynamic coordinate.

The volume \(V\), temperature \(T\), and pressure \(P\) retain their
usual thermodynamic meanings.

The state-space construction does not require \(n\) to be the only
density variable. Physical mass density may be introduced separately.

We write
\begin{equation}
\boxed{
\rho=\alpha n,
}
\label{eq:rhoalpha}
\end{equation}
where \(\alpha\) is a conversion coefficient with the dimensions
required to transform Point Density into mass density.

Equation~\eqref{eq:rhoalpha} is a constitutive identification, not a
measure-theoretic identity.

More generally, one may define mass through
\begin{equation}
\dd M=m(x)\,\dd\LambdaP.
\end{equation}

The homogeneous relation \(\rho=\alpha n\) is the simplest special
case.

\section{Point-Density Thermodynamic Postulate}

The central thermodynamic assumption studied in this paper is

\begin{equation}
\boxed{
PV
=
n n_*RT
\left(
\frac{\partial V}{\partial n}
\right)_T.
}
\label{eq:postulate}
\end{equation}

Here \(n_*\) is a reference Point-Density scale.

Its role is dimensional: the combination
\[
n_*\frac{\partial\ln V}{\partial n}
\]
is dimensionless.

If \(n\) has been normalized to a dimensionless variable, one may set
\[
n_*=1.
\]

Equation~\eqref{eq:postulate} is treated here as a proposed
constitutive postulate. It is not derived from the definition of a
measure.

Dividing by \(V\),
\begin{equation}
P
=
nRT
\left[
n_*
\left(
\frac{\partial\ln V}{\partial n}
\right)_T
\right].
\end{equation}

Define
\begin{equation}
\boxed{
Z_{\Lambda}(n,T)
=
n_*
\left(
\frac{\partial\ln V}{\partial n}
\right)_T.
}
\label{eq:Zdef}
\end{equation}

The postulate becomes

\begin{equation}
\boxed{
P=nRTZ_{\Lambda}(n,T).
}
\label{eq:EOS}
\end{equation}

This equation is the central constitutive equation of the present
formulation.

\section{Interpretation of \(Z_{\Lambda}\)}

The quantity
\[
Z_{\Lambda}
\]
is called the Point-Density response function.

It measures the logarithmic volume response to a change in Point
Density:
\begin{equation}
Z_{\Lambda}
=
n_*\frac{\partial\ln V}{\partial n}.
\end{equation}

Equivalently,
\begin{equation}
\frac{\partial\ln V}{\partial n}
=
\frac{Z_{\Lambda}}{n_*}.
\end{equation}

Integration gives
\begin{equation}
\boxed{
V(n,T)
=
V_0(T)
\exp
\left[
\frac{1}{n_*}
\int_{n_0}^{n}
Z_{\Lambda}(n',T)\,\dd n'
\right].
}
\label{eq:Vreconstruction}
\end{equation}

Thus specification of \(Z_{\Lambda}\), together with a reference
state, determines the volume response.

Conversely, experimental measurements of \(V(n,T)\) determine
\(Z_{\Lambda}\) through equation~\eqref{eq:Zdef}.

\section{Thermodynamic Potential}

For a homogeneous system, let
\[
f(n,T)
\]
denote the Helmholtz free energy per unit physical volume.

The thermodynamic identity
\begin{equation}
\boxed{
P=n
\left(
\frac{\partial f}{\partial n}
\right)_T-f
}
\label{eq:pressurefree}
\end{equation}
follows from the usual Euler relation when \(n\) is used as the
extensive-density coordinate.

Substitution of
\[
P=nRTZ_{\Lambda}
\]
gives
\begin{equation}
n f_n-f=nRTZ_{\Lambda}.
\end{equation}

Therefore
\begin{equation}
\frac{\partial}{\partial n}
\left(
\frac fn
\right)
=
\frac{RTZ_{\Lambda}}{n}.
\end{equation}

Integration gives
\begin{equation}
\boxed{
f(n,T)
=
nRT
\int_{n_r}^{n}
\frac{Z_{\Lambda}(n',T)}{n'}\,\dd n'
+nA(T).
}
\label{eq:freeenergy}
\end{equation}

The function \(A(T)\) is not determined by the mechanical equation of
state alone.

This is a standard thermodynamic fact: an equation of state determines
part of the thermodynamic potential, but caloric information is
required to determine the complete free energy.

\section{Entropy}

The entropy density is
\begin{equation}
s
=
-\left(
\frac{\partial f}{\partial T}
\right)_n.
\end{equation}

Differentiating equation~\eqref{eq:freeenergy},
\begin{equation}
\boxed{
s
=
-Rn
\int_{n_r}^{n}
\frac{
Z_{\Lambda}(n',T)
+
T Z_{\Lambda,T}(n',T)
}{n'}
\,\dd n'
-nA'(T).
}
\label{eq:entropy}
\end{equation}

The entropy per unit Point Density is
\begin{equation}
\sigma=\frac sn.
\end{equation}

Hence
\begin{equation}
\boxed{
\sigma
=
-R
\int_{n_r}^{n}
\frac{
Z_{\Lambda}
+
TZ_{\Lambda,T}
}{n'}
\,\dd n'
-A'(T).
}
\label{eq:sigmapoint}
\end{equation}

\section{Internal Energy}

The internal-energy density satisfies
\[
e=f-Tf_T.
\]

Consequently,
\begin{equation}
\boxed{
e
=
-nRT^2
\frac{\partial}{\partial T}
\left[
\int_{n_r}^{n}
\frac{Z_{\Lambda}(n',T)}{n'}\,\dd n'
\right]
+n[A(T)-TA'(T)].
}
\label{eq:energy}
\end{equation}

The internal energy per unit Point Density is
\[
\varepsilon=\frac en.
\]

Therefore
\begin{equation}
\boxed{
\varepsilon
=
-RT^2
\frac{\partial}{\partial T}
\left[
\int_{n_r}^{n}
\frac{Z_{\Lambda}(n',T)}{n'}\,\dd n'
\right]
+A(T)-TA'(T).
}
\label{eq:epsilon}
\end{equation}

\section{Chemical Potential and Integrability}

The chemical potential associated with Point Density is
\begin{equation}
\boxed{
\mu_{\mathrm{chem}}
=
\left(
\frac{\partial f}{\partial n}
\right)_T.
}
\end{equation}

From
\[
P=n\mu_{\mathrm{chem}}-f,
\]
we obtain
\begin{equation}
\boxed{
\mu_{\mathrm{chem}}
=
\frac{f+P}{n}.
}
\label{eq:chem}
\end{equation}

The existence of a single free-energy function imposes integrability
conditions.

For example,
\begin{equation}
\boxed{
\left(
\frac{\partial s}{\partial n}
\right)_T
=
-
\left(
\frac{\partial\mu_{\mathrm{chem}}}{\partial T}
\right)_n.
}
\label{eq:maxwell}
\end{equation}

Any phenomenological \(Z_{\Lambda}(n,T)\) used in the theory must be
compatible with these thermodynamic integrability requirements.

\section{Ideal Point-Density Limit}

The simplest choice is
\begin{equation}
\boxed{
Z_{\Lambda}=1.
}
\end{equation}

The equation of state becomes
\begin{equation}
\boxed{
P=nRT.
}
\label{eq:ideal}
\end{equation}

The free energy is
\begin{equation}
f
=
nRT\ln\frac{n}{n_r}
+nA(T).
\end{equation}

Choosing \(A(T)\) to give a constant heat capacity \(c_v^{(\Lambda)}\)
per unit Point Density gives
\begin{equation}
\boxed{
\varepsilon=c_v^{(\Lambda)}T.
}
\end{equation}

The entropy becomes
\begin{equation}
\boxed{
\sigma
=
c_v^{(\Lambda)}
\ln\frac{T}{T_r}
-
R\ln\frac{n}{n_r}
+\sigma_r.
}
\end{equation}

The enthalpy per Point Density is
\begin{equation}
h
=
\varepsilon+\frac Pn,
\end{equation}
and therefore
\begin{equation}
\boxed{
h=
(c_v^{(\Lambda)}+R)T.
}
\end{equation}

Thus
\begin{equation}
\boxed{
c_p^{(\Lambda)}-c_v^{(\Lambda)}=R.
}
\end{equation}

\section{Adiabatic Relations}

For the ideal Point-Density model,
\[
\dd\sigma=0
\]
gives
\begin{equation}
c_v^{(\Lambda)}
\frac{\dd T}{T}
=
R\frac{\dd n}{n}.
\end{equation}

Defining
\[
\gamma_{\Lambda}
=
\frac{c_p^{(\Lambda)}}{c_v^{(\Lambda)}},
\]
we obtain
\begin{equation}
\boxed{
T\propto n^{\gamma_{\Lambda}-1}.
}
\end{equation}

Since
\[
P=nRT,
\]
it follows that
\begin{equation}
\boxed{
P\propto n^{\gamma_{\Lambda}}.
}
\end{equation}

These equations follow internally from the Point-Density thermodynamic
postulate plus the ideal choice \(Z_{\Lambda}=1\).

\section{Mass Density and the Conventional Limit}

Suppose physical mass density is related to Point Density by
\[
\rho=\alpha n.
\]

Then
\[
n=\frac{\rho}{\alpha}.
\]

The ideal Point-Density equation becomes
\begin{equation}
\boxed{
P=\frac{\rho RT}{\alpha}.
}
\end{equation}

If one makes the additional calibration
\begin{equation}
\boxed{
\alpha=M,
}
\end{equation}
where \(M\) is the conventional molar mass, then
\begin{equation}
P=\frac{\rho RT}{M}.
\end{equation}

This is the conventional ideal-gas equation.

The important logical point is that
\[
\alpha=M
\]
is a calibration condition, not a consequence of the definition of
Point Density.

Consequently, conventional ideal-gas thermodynamics is recovered as a
special case of the generalized description.

\section{First Point-Density Correction}

A natural phenomenological expansion is
\begin{equation}
\boxed{
Z_{\Lambda}
=
1+B_{\Lambda}(T)n
+C_{\Lambda}(T)n^2+\cdots.
}
\label{eq:virial}
\end{equation}

The first-order approximation is
\begin{equation}
Z_{\Lambda}
=
1+B_{\Lambda}(T)n.
\end{equation}

The equation of state is then
\begin{equation}
\boxed{
P
=
nRT
\left[
1+B_{\Lambda}(T)n
\right].
}
\label{eq:firstEOS}
\end{equation}

The corresponding free energy is
\begin{equation}
\boxed{
f
=
nRT\ln\frac{n}{n_r}
+
n^2RTB_{\Lambda}(T)
+nA(T).
}
\end{equation}

The internal energy per Point Density is
\begin{equation}
\boxed{
\varepsilon
=
c_v^{(\Lambda)}T
-
RT^2B_{\Lambda}'(T)n.
}
\label{eq:firstenergy}
\end{equation}

Thus the temperature dependence of \(B_{\Lambda}\) couples the
mechanical and caloric equations of state.

If
\[
B_{\Lambda}'(T)=0,
\]
then
\begin{equation}
\varepsilon=c_v^{(\Lambda)}T.
\end{equation}

\section{Mechanical Stability}

Local mechanical stability requires
\begin{equation}
\boxed{
\left(
\frac{\partial P}{\partial n}
\right)_T>0.
}
\end{equation}

For
\[
P=nRT(1+B_{\Lambda}n),
\]
we obtain
\begin{equation}
\left(
\frac{\partial P}{\partial n}
\right)_T
=
RT(1+2B_{\Lambda}n).
\end{equation}

Hence the first-order approximation requires
\begin{equation}
\boxed{
1+2B_{\Lambda}n>0.
}
\end{equation}

This condition is a stability condition for the truncated equation of
state. It should not by itself be interpreted as evidence for a new
phase transition.

\section{General Adiabatic Sound Speed}

The adiabatic sound speed is defined conventionally by
\begin{equation}
\boxed{
c_s^2
=
\left(
\frac{\partial P}{\partial\rho}
\right)_s.
}
\end{equation}

Using
\[
\rho=\alpha n,
\]
one has
\begin{equation}
c_s^2
=
\frac1\alpha
\left(
\frac{\partial P}{\partial n}
\right)_s.
\end{equation}

For a general equation of state
\[
P=P(n,T),
\]
standard thermodynamic identities give
\begin{equation}
\boxed{
c_s^2
=
\frac1\alpha
\left[
P_n+
\frac{TP_T^2}
{\alpha n^2 c_v}
\right],
}
\label{eq:generalcs}
\end{equation}
where \(c_v\) is the specific heat at constant Point Density expressed
in the corresponding mass-normalized convention.

For
\[
P=nRTZ_{\Lambda}(n,T),
\]
we have
\begin{align}
P_n
&=
RT
\left(
Z_{\Lambda}
+nZ_{\Lambda,n}
\right),\\
P_T
&=
nR
\left(
Z_{\Lambda}
+TZ_{\Lambda,T}
\right).
\end{align}

Consequently,
\begin{equation}
\boxed{
c_s^2
=
\frac{RT}{\alpha}
\left(
Z_{\Lambda}+nZ_{\Lambda,n}
\right)
+
\frac{TR^2}
{\alpha^2c_v}
\left(
Z_{\Lambda}+TZ_{\Lambda,T}
\right)^2.
}
\label{eq:csZ}
\end{equation}

For \(Z_{\Lambda}=1\),
\begin{equation}
c_s^2
=
\frac{RT}{\alpha}
+
\frac{TR^2}{\alpha^2c_v}.
\end{equation}

With the conventional calibration \(\alpha=M\) and
\[
c_v=\frac{R}{M(\gamma-1)},
\]
this becomes
\begin{equation}
\boxed{
c_s^2=\frac{\gamma RT}{M}.
}
\end{equation}

Thus the conventional result is recovered without requiring it as an
initial assumption.

\section{Spatially Nonuniform Point-Density Thermodynamics}

The homogeneous theory can be extended to nonuniform equilibrium
states.

Let
\[
n=n(\vect{x}).
\]

A minimal gradient free-energy functional is
\begin{equation}
\boxed{
\mathcal F[n,T]
=
\int_{\Omega}
\left[
f(n,T)
+
\frac{\kappa}{2}
|\nabla n|^2
\right]
\dd V.
}
\label{eq:functional}
\end{equation}

Here \(\kappa\) is a phenomenological gradient coefficient.

The functional derivative is
\begin{equation}
\boxed{
\frac{\delta\mathcal F}{\delta n}
=
\frac{\partial f}{\partial n}
-
\kappa\nabla^2n.
}
\label{eq:functionalderivative}
\end{equation}

Thus the chemical potential generalizes to
\begin{equation}
\boxed{
\mu_{\mathrm{chem}}
=
f_n-\kappa\nabla^2n.
}
\end{equation}

The homogeneous thermodynamic theory is recovered whenever
\[
\nabla n=0.
\]

The gradient formulation therefore provides a thermodynamic description
of spatially nonuniform Point Density without requiring any additional
mechanical or wave-mechanical postulate.

\section{Equilibrium Condition for the Gradient Theory}

At fixed temperature and appropriate conserved total Point Density,
equilibrium requires the functional derivative of the thermodynamic
potential to be spatially constant.

Thus
\begin{equation}
\boxed{
f_n-\kappa\nabla^2n
=
\mu_0,
}
\label{eq:equilibriumgradient}
\end{equation}
where \(\mu_0\) is a constant Lagrange multiplier associated with
conservation of total Point Density.

Linearizing about a homogeneous state
\[
n=n_0+\delta n,
\]
gives
\begin{equation}
\left[
f_{nn}(n_0,T)
-
\kappa\nabla^2
\right]\delta n=0.
\end{equation}

This equation describes the equilibrium spatial susceptibility of the
Point-Density field.

It is a static thermodynamic equation and does not require a dynamical
wave equation.

\section{Measure Dependence and Representation}

The measure-theoretic construction clarifies an important issue.

Suppose the same Point Density Measure \(\Lambda\) is represented with
respect to two reference measures \(\mu_1\) and \(\mu_2\):
\[
n_1=\frac{\dd\Lambda}{\dd\mu_1},
\qquad
n_2=\frac{\dd\Lambda}{\dd\mu_2}.
\]

Where the corresponding Radon--Nikodym derivatives exist,
\begin{equation}
\boxed{
n_2
=
n_1
\frac{\dd\mu_1}{\dd\mu_2}.
}
\end{equation}

Thus the numerical density is representation-dependent.

The intrinsic quantity is the measure \(\Lambda\).

For thermodynamics, physical volume must therefore be specified when
\(n\) is interpreted as a thermodynamic density:
\[
n=\frac{\dd\Lambda}{\dd V}.
\]

This avoids an ambiguity that would arise if an arbitrary reference
measure were silently used in the pressure-volume relation.

\section{Relation to Conventional Density}

Let the conventional molar density be
\[
n_m=\frac{\rho}{M}.
\]

From
\[
\rho=\alpha n,
\]
we obtain
\begin{equation}
n=\frac{M}{\alpha}n_m.
\end{equation}

Define
\begin{equation}
q=\frac{\alpha}{M}.
\end{equation}

Then
\begin{equation}
n=\frac{n_m}{q}.
\end{equation}

The conventional compressibility factor is
\[
Z_{\mathrm{conv}}
=
\frac{PM}{\rho RT}.
\]

The Point-Density response is
\[
Z_{\Lambda}
=
\frac{P}{nRT}.
\]

Therefore
\begin{equation}
\boxed{
Z_{\Lambda}=qZ_{\mathrm{conv}}.
}
\label{eq:comparison}
\end{equation}

This equation is useful for distinguishing three possibilities:

\begin{enumerate}
\item \(q=1\): the Point Density is numerically equivalent to molar
density after calibration;
\item \(q\neq1\) but constant: the Point-Density representation is a
rescaled density description;
\item \(q=q(n,T,\ldots)\): the mapping between Point Density and
conventional mass density itself becomes state-dependent.
\end{enumerate}

Only the latter possibilities can lead to predictions not reducible to
a simple constant rescaling, and even then independent experimental
evidence is required.

\section{What Is and Is Not a New Physical Assumption?}

It is useful to separate the logical layers of the construction.

\subsection{Mathematical layer}

The following are mathematical definitions:

\begin{equation}
\Lambda:\mathcal B\rightarrow[0,\infty],
\end{equation}

\begin{equation}
n=\frac{\dd\Lambda}{\dd V},
\end{equation}

and the associated Radon--Nikodym construction.

No modification of physical law is implied by these definitions.

\subsection{Thermodynamic layer}

The relation
\begin{equation}
P=nRTZ_{\Lambda}
\end{equation}
is an additional constitutive postulate.

It is not a consequence of measure theory.

\subsection{Calibration layer}

The relation
\[
\rho=\alpha n
\]
connects the Point-Density description with physical mass density.

The value of \(\alpha\) must be specified independently.

\subsection{Empirical layer}

A claim that Point Density describes a physically distinct property
requires evidence that:

\begin{enumerate}
\item \(\Lambda\) has an operational definition independent of the
thermodynamic data being fitted;
\item \(n=\dd\Lambda/\dd V\) can be determined experimentally;
\item the resulting \(n\) predicts thermodynamic observables; and
\item the predictions cannot be reduced to an ordinary change of
density variable.
\end{enumerate}

This separation prevents the mathematical reformulation from being
mistaken for an experimentally established modification of
thermodynamics.

\section{Operational Requirements}

For the theory to become empirically testable, the Point Density
Measure must be associated with an operational procedure.

An experiment would need to determine a quantity
\[
\Lambda(A)
\]
for physical regions \(A\subset\Omega\).

For a homogeneous state,
\[
n=\frac{\Lambda(A)}{V(A)}.
\]

Independent measurements of pressure and temperature could then be
used to calculate
\begin{equation}
\boxed{
Z_{\Lambda}
=
\frac{P}{nRT}.
}
\end{equation}

If the first-order model is used,
\begin{equation}
\boxed{
B_{\Lambda}(T)
=
\frac{1}{n}
\left[
\frac{P}{nRT}-1
\right].
}
\end{equation}

The important requirement is that \(B_{\Lambda}\) be determined as a
function of temperature from multiple measurements rather than fitted
independently at every state.

The free-energy construction then provides additional predictions for
entropy and internal energy.

Thus the theory is constrained simultaneously by:

\[
P(n,T),
\qquad
s(n,T),
\qquad
e(n,T),
\qquad
c_v(n,T),
\qquad
c_s(n,T).
\]

\section{Comparison with Established Thermodynamics}

The framework does not replace the standard thermodynamic identities.

The following relations remain unchanged:
\begin{align}
F&=U-TS,\\
P&=-\left(\frac{\partial F}{\partial V}\right)_T,\\
S&=-\left(\frac{\partial F}{\partial T}\right)_V.
\end{align}

What changes is the choice of density coordinate used to parameterize
the thermodynamic state.

In the present formulation,
\[
n=\frac{\dd\Lambda}{\dd V}
\]
is used in place of assuming
\[
n=N/V.
\]

Consequently, the framework should initially be regarded as a
measure-theoretic extension of the thermodynamic state-space
description.

A stronger physical interpretation requires additional empirical
input.

\section{Limitations}

Several limitations should be stated explicitly.

First, the Point Density Measure has not been assigned a universal
microscopic physical interpretation in this paper.

Second, the normalization \(n_*\) remains part of the constitutive
specification.

Third, the mapping
\[
\rho=\alpha n
\]
is assumed only as the simplest homogeneous relation.

Fourth, the equation
\[
P=nRTZ_{\Lambda}
\]
is a postulate and is not derived from statistical mechanics in the
present work.

Fifth, the ideal limit
\[
Z_{\Lambda}=1
\]
does not distinguish the framework experimentally from conventional
ideal-gas thermodynamics if the calibration
\[
\alpha=M
\]
is imposed.

Finally, no experimental claim is made here that the Point Density
Measure represents a previously unknown physical degree of freedom.

The present paper establishes the formal thermodynamic framework and
identifies the conditions under which such a claim could be tested.

\section{Foundational Interpretation}

The main conceptual proposal can be summarized as follows.

Conventional thermodynamics often begins with the extensive variable
\(N\) and constructs density by division:
\[
n_{\mathrm{conv}}=\frac NV.
\]

The present formulation reverses the logical order.

The primitive object is a positive measure:
\[
\Lambda.
\]

Physical volume then provides a reference measure:
\[
V.
\]

The Point Density is obtained through
\[
\boxed{
n=\frac{\dd\Lambda}{\dd V}.
}
\]

Thermodynamic constitutive information is subsequently expressed as
\[
\boxed{
P=P(n,T).
}
\]

The proposed law selects the particular representation
\[
\boxed{
P=nRTZ_{\Lambda}(n,T).
}
\]

Thus the conceptual hierarchy is

\begin{equation}
\boxed{
\Lambda
\longrightarrow
\frac{\dd\Lambda}{\dd V}
=n
\longrightarrow
Z_{\Lambda}
\longrightarrow
P.
}
\end{equation}

This hierarchy separates the mathematical definition of density from
the constitutive law relating density to pressure.

Such a separation is useful independently of whether the Point Density
ultimately proves to be physically distinct from conventional density.

\section{Conclusions}

A measure-theoretic formulation of thermodynamic density has been
constructed from the Point Density Measure framework.

The primitive object is a positive measure
\[
\Lambda,
\]
while the thermodynamic Point Density is its Radon--Nikodym derivative
with respect to physical volume:
\[
\boxed{
n=\frac{\dd\Lambda}{\dd V}.
}
\]

No identification
\[
n=N/V
\]
is made at the definitional level.

The proposed thermodynamic constitutive relation
\[
PV=n n_*RT
\left(
\frac{\partial V}{\partial n}
\right)_T
\]
can be written as
\[
\boxed{
P=nRTZ_{\Lambda}(n,T).
}
\]

A corresponding Helmholtz free-energy density is
\[
\boxed{
f(n,T)
=
nRT
\int
\frac{Z_{\Lambda}(n',T)}{n'}\,\dd n'
+nA(T),
}
\]
from which entropy, internal energy, chemical potential, and
thermodynamic consistency relations follow.

The ideal choice
\[
Z_{\Lambda}=1
\]
gives
\[
P=nRT.
\]

With the additional calibration
\[
\rho=Mn,
\]
ordinary ideal-gas thermodynamics is recovered.

This demonstrates an important methodological point: the Point-Density
formalism does not automatically imply new physical laws. A
measure-theoretic change of primitive variables can reproduce
established thermodynamics.

For the formulation to constitute a physically distinguishable
theory, the Point Density Measure must instead be independently
specified and experimentally accessible.

The first-order extension
\[
Z_{\Lambda}
=
1+B_{\Lambda}(T)n
\]
provides a natural phenomenological test, while the gradient
functional
\[
\mathcal F
=
\int
\left[
f(n,T)+\frac{\kappa}{2}|\nabla n|^2
\right]\dd V
\]
provides a thermodynamic description of spatially nonuniform Point
Density.

The central result of the paper is therefore not a claim that
conventional thermodynamics is incorrect, but a precise formulation of
a broader thermodynamic state-space in which density is derived from an
underlying measure.

The physical significance of this broader formulation remains an
empirical question.


\end{document}